\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{tikz}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Counterexamples to the graph grabbing conjecture}, pdfauthor={Dylan Ireland}}

\newtheorem{theorem}{Theorem}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}{Lemma}
\newtheorem{claim}{Claim}
\newtheorem{conjecture}{Conjecture}
\newtheorem{question}{Question}

\newcommand{\file}[1]{\texttt{#1}}

\tikzset{
  big/.style={circle, draw, inner sep=0pt, minimum size=5.8mm, font=\small},
  small/.style={circle, draw, inner sep=0pt, minimum size=4.2mm, font=\scriptsize},
  dot/.style={circle, draw, inner sep=0pt, minimum size=2mm},
  one/.style={fill=black!20},
  two/.style={fill=white},
  every label/.style={font=\small, inner sep=1pt}
}

\title{Counterexamples to the graph grabbing conjecture}
\author{Dylan Ireland}
\date{December 2026}

\begin{document}

\begin{abstract}
In the graph grabbing game two players take turns removing a vertex from a connected graph with
nonnegative weights on its vertices. The graph that is left must stay connected, and each player
collects the weights of the vertices he or she removes. Seacrest and Seacrest conjectured in 2012 that on
every connected bipartite graph with an even number of vertices the first player can secure at least half
of the total weight. This is false. The first counterexample was published on GitHub in November 2026 by the user
iimizu, with a proof that the program Lean has checked. It has $20$ vertices and weights $0$ and $1$. We found the
same weighted graph independently, and we show with an argument of Hollom and an exhaustive computer search that no
counterexample with these weights has fewer vertices and that no other one has $20$ vertices. We also give smaller
counterexamples with other weights, and infinitely many with a proof by hand. For every $m\ge 4$ we take the complete
bipartite graph $K_{m,m}$ minus a perfect matching, attach a leaf to every vertex, and give weights with total $4m+1$
for which the second player can secure $2m+1$. For $m=4$ this is the cube with a leaf on every vertex, and the first
player gets only $8$ of $17$. A conjecture of Eoh and Choi on weights $0$ and $1$ and a conjecture of Hollom are false
as well. Whether the first player can
always secure some fixed positive fraction of the total weight on connected bipartite graphs with an even number of
vertices, a question of Walczak, stays open.
\end{abstract}

\maketitle

\section{Introduction}

Two players, Alice and Bob, play on a finite connected graph in which every vertex $v$ has a weight
$w(v)\ge 0$. They take turns, and Alice begins. A move removes one vertex and collects its weight, and the
vertices that are left must induce a connected graph (the empty graph counts as connected). The game ends when no
vertex is left. Each player wants to collect as much weight as possible. This is the \emph{graph grabbing game}. We say
that a player \emph{can secure} $c$ if he or she has a strategy that collects at least $c$ in total, whatever the other
player does. The largest total that Alice can secure is what she collects when both players play best. We say that she
\emph{gets} this total, and that Bob gets the rest.

On a path with an even number of vertices Alice can secure half of the total weight: color the vertices
alternately red and blue, and she can take all the red ones or all the blue ones, whichever she prefers. This
is the first puzzle in Winkler's book \cite{Winkler}, where the path is a row of coins. Rosenfeld
\cite{Rosenfeld} proposed the game for trees. Micek and Walczak \cite{MW} and, independently, Cibulka, Kyn\v{c}l,
M\'esz\'aros, Stola\v{r} and Valtr \cite{CKMSV} studied it on all connected graphs. Micek and Walczak showed that on
every tree with an even number of vertices Alice can secure a quarter of the total weight, and they conjectured that
she can secure half. D.~E. Seacrest and T. Seacrest \cite{SS} proved this.

The number of vertices has to be even: on a path with three vertices and all the weight in the middle Alice gets
nothing. The graph matters too. If a leaf of weight $0$ is attached to every vertex of a complete graph with $n$
vertices of weight $1$, then Alice gets $1$ of $n$ \cite[Example 2]{MW}. For bipartite graphs Seacrest and
Seacrest made the following conjecture.

\begin{conjecture}[Seacrest and Seacrest {\cite[Conjecture 5]{SS}}]\label{conj:half}
On every connected bipartite graph with an even number of vertices and nonnegative weights the
first player can secure at least half of the total weight.
\end{conjecture}

They write that they know of no example where this fails. The conjecture has been proved for complete
bipartite graphs with trees attached to their vertices \cite{EEM}, for blow-ups of trees and of even cycles \cite{BK},
for weights $0$ and $1$ on graphs without a certain family of induced subgraphs \cite{EC}, and for further classes
defined by forbidden induced subgraphs, in \cite{DEM} for all weights and in \cite{Correia} with a condition on the
weights. In general it was open until November 2026, as is said in \cite{BK,Hollom} and, in 2026, in \cite{BdSN} and
\cite[p.~50]{Badiambile}. It is false.

On 27 November 2026 the GitHub user iimizu published a connected bipartite graph with $20$ vertices, $23$ edges and
weights $0$ and $1$ on which Alice gets only $4$ of $9$, with a proof that the program Lean has checked \cite{iimizu}.
We did not know this when the first version of this paper appeared in December 2026. The graph is the one in
Theorem~\ref{thm:twenty}, which we had found independently. As far as we know, the following is new here: the infinite
family with a proof by hand (Theorem~\ref{thm:family}), the examples with $16$ and with $14$ vertices, the result that no
counterexample with weights $0$ and $1$ has fewer than $20$ vertices and that there is only one with $20$
(Theorem~\ref{thm:least}), and the consequences for two related conjectures (Corollary~\ref{cor:related}).

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.98]
  \node[big,one,label=above:$x_2$] (x2) at (0,4) {2};
  \node[big,two,label=above:$y_4$] (y4) at (4,4) {1};
  \node[big,one,label=below:$x_1$] (x1) at (4,0) {2};
  \node[big,two,label=below:$y_3$] (y3) at (0,0) {1};
  \node[big,two,label=above:$y_1$] (y1) at (1.06,2.94) {2};
  \node[big,one,label=above:$x_3$] (x3) at (2.94,2.94) {2};
  \node[big,two,label=below:$y_2$] (y2) at (2.94,1.06) {1};
  \node[big,one,label=below:$x_4$] (x4) at (1.06,1.06) {2};
  \node[small,two] (lx2) at (-0.68,4.68) {1};
  \node[small,one] (ly4) at (4.68,4.68) {0};
  \node[small,two] (lx1) at (4.68,-0.68) {1};
  \node[small,one] (ly3) at (-0.68,-0.68) {0};
  \node[small,one] (ly1) at (1.68,2.32) {0};
  \node[small,two] (lx3) at (2.32,2.32) {1};
  \node[small,one] (ly2) at (2.32,1.68) {0};
  \node[small,two] (lx4) at (1.68,1.68) {1};
  \draw (x2)--(y4)--(x1)--(y3)--(x2) (y1)--(x3)--(y2)--(x4)--(y1)
        (x2)--(y1) (y4)--(x3) (x1)--(y2) (y3)--(x4)
        (x2)--(lx2) (y4)--(ly4) (x1)--(lx1) (y3)--(ly3) (y1)--(ly1) (x3)--(lx3) (y2)--(ly2) (x4)--(lx4);
\end{tikzpicture}
\caption{The cube with a leaf on every vertex. The numbers in the circles are the weights, and gray and
white are the two classes of the bipartite graph. The total is $17$. With best play Alice gets $8$ and Bob
gets $9$.}
\label{fig:cube}
\end{figure}

Our simplest example is the cube with a leaf on every vertex and the weights in Figure~\ref{fig:cube}. It is the
first of an infinite family (Theorem~\ref{thm:family}). In the example of \cite{iimizu} with $20$ vertices
all weights are $0$ or $1$ (Theorem~\ref{thm:twenty}), and no example with such weights has fewer vertices
(Theorem~\ref{thm:least}). The smallest example that we know has $14$ vertices (Section~\ref{sec:questions}).
Theorem~\ref{thm:family} is proved in full in Section~\ref{sec:family}. The other two
theorems rest on computations, and Section~\ref{sec:zeroone} says on which. In
Section~\ref{sec:consequences} we show that two related conjectures are false as well.

Our examples refute only the constant one half. Whether the first player can always secure some fixed positive fraction of the total
weight on bipartite graphs with an even number of vertices is a question of Walczak \cite[Problem 10.2]{Walczak}, which our
examples do not answer (Section~\ref{sec:questions}).

\section{The family}\label{sec:family}

\subsection{The graphs and the weights}

Let $m\ge3$. The graph $G_m$ has $4m$ vertices. Its \emph{core} consists of the vertices $x_1,\dots,x_m$ and
$y_1,\dots,y_m$, where $x_i$ and $y_j$ are adjacent exactly when $i\ne j$. This is the complete bipartite graph
$K_{m,m}$ minus a perfect matching, also called a crown graph, and for $m=4$ it is the cube. Every core vertex $v$ also has its own
\emph{leaf}, a vertex that is adjacent to $v$ only. The graph $G_m$ is connected and bipartite: the $x_i$
and the leaves of the $y_i$ form one class. The weights are
\begin{center}
$2$ on every $x_i$,\quad $1$ on the leaf of every $x_i$,\quad $2$ on $y_1$,\quad $1$ on every other $y_i$,\quad
$0$ on the leaf of every $y_i$,
\end{center}
and their sum is $2m+m+2+(m-1)=4m+1$.

\begin{theorem}\label{thm:family}
Let $m\ge4$. On $G_m$ with these weights Bob can secure at least $2m+1$ of the total weight $4m+1$. So
Conjecture~\ref{conj:half} fails for every one of these graphs.
\end{theorem}

For $m=4$, $5$ and $6$ the bound is exact, because Alice can secure $2m$. For $m=3$ the bound does not hold, because Alice
gets $7$ of $13$. Both facts are computations (Section~\ref{sec:computations}). The weights can also be made positive:
both players remove the same number of vertices, so adding $1$ to every weight does not change the difference of their
totals. On the cube with its leaves Alice then gets $16$ of $33$.

\subsection{Points instead of weights}

The rest of this section is the proof of the theorem. Each player removes $2m$ vertices. If we subtract $1$ from every
weight, both totals go down by $2m$ and
their difference stays the same. The new weights are $1$ on the $m+1$ vertices $x_1,\dots,x_m,y_1$, which we call
\emph{heavy}, $-1$ on the leaves of the $y_i$, and $0$ on all other vertices. We say that Bob gets a \emph{point}
when he removes a heavy vertex, and also when Alice removes the leaf of some $y_i$.

\begin{lemma}\label{lem:points}
If Bob gets $s$ points in the whole game, then Alice's total minus Bob's total is $2m+1-2s$.
\end{lemma}

\begin{proof}
Let $s=h+l$, where Bob removes $h$ heavy vertices and Alice removes $l$ leaves of the $y_i$. In the new weights
Alice has $(m+1-h)-l$ and Bob has $h-(m-l)$. The difference is $2m+1-2h-2l$.
\end{proof}

So it is enough to show that Bob can get $m+1$ points. Then he is at least $1$ ahead, and since the two totals
add up to $4m+1$, he has at least $2m+1$. A point is never lost again. From now on Bob forgets the weights and
collects points. We say that a position is \emph{worth} $k$ if from there on Bob can get at least $k$ further
points, whatever Alice does.

Bob plays in two phases. At first he always takes the vertex whose leaf Alice has just removed. Every such round
gives him a point. This goes on until only two $x$'s or only two $y$'s are left. The second phase is the endgame
from there, and Lemmas~\ref{lem:twox} and~\ref{lem:twoy} say how many points it is worth.

\subsection{Positions and moves}

At every moment the core vertices that are left induce a connected graph, the \emph{core of the position}. We call
a core vertex \emph{leafy} as long as its leaf is there, and \emph{bare} afterwards. A player who removes the leaf
of $v$ \emph{bares} $v$, and a player who removes $v$ itself \emph{takes} $v$. While the core has at least two
vertices, the legal moves are these. Every leafy vertex can be bared. A bare vertex $v$ can be taken exactly when
the core without $v$ is connected, and then we call $v$ \emph{free}. A leafy vertex cannot be taken, because its
leaf would be cut off. In these words Bob gets a point
\begin{center}
when he takes some $x_i$ or $y_1$, and when Alice bares some $y_i$.
\end{center}
All positions below have at least two core vertices, and each claim is settled as soon as Bob has the
points that it promises. After that he can make any legal moves.

We call a position \emph{full} if all its core vertices are leafy and Alice is to move. In a full position Alice has to
bare a vertex $v$. If $v$ is one of the $y$'s, Bob has a point. If $v$ is free, Bob can take it, and the position is
full again.

\subsection{One vertex left on one side}

Suppose that the core is a star: one side has only one vertex $c$, the center, and the other side has $t\ge1$
vertices, all of them adjacent to $c$. A bare vertex other than $c$ is always free. The center, if it is bare, is free
only when $t=1$.

\begin{lemma}\label{lem:star}
Let the core be a star with center $c$ and $t\ge1$ other vertices.
\begin{enumerate}
\item[\textup{(a)}] If $c$ is heavy and bare, all others are leafy and Bob is to move, the position is worth $1$.
\item[\textup{(b)}] If $c$ is some $x_i$ and bare, exactly one of the others is bare, at least one is leafy and Alice is to
move, the position is worth $1$.
\item[\textup{(c)}] A full position is worth $1$.
\item[\textup{(d)}] If $c=y_1$ and $t\ge2$, a full position is worth $2$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) We use induction on $t$. If $t=1$, Bob takes $c$. If $t\ge2$, he bares some $v\ne c$. The center is not free.
If Alice takes $v$, we are in (a) with $t-1$. Otherwise she bares another vertex $v'\ne c$. If $c$ is an $x$, then $v'$ is a $y$ and
Bob has his point. If $c=y_1$, then $v$ is an $x$ and Bob takes it.

(b) This is the position after Bob's first move in (a), with $t\ge2$ and an $x$ in the center. We have just seen that he gets a point
from there.

(c) Alice bares a vertex. If it is a $y$, Bob has a point. If it is an $x$ other than $c$, it is free and Bob takes it.
If it is $c$ and $c$ is an $x$, we are in (a).

(d) If Alice bares an $x$, Bob takes it, and (c) gives a second point. If she bares $y_1$, Bob has a point, and
(a) gives a second one.
\end{proof}

\subsection{Two \texorpdfstring{$x$}{x}'s left}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.9]
  \begin{scope}
    \node[dot,two,label=above:$\alpha$] (a) at (0,0) {};
    \node[dot,one,label=above left:$x_p$] (p) at (1.3,0) {};
    \node[dot,one,label=above right:$x_q$] (q) at (3.9,0) {};
    \node[dot,two,label=above:$\beta$] (b) at (5.2,0) {};
    \node[dot,two] (c1) at (2.6,0.8) {};
    \node[dot,two] (c2) at (2.6,0.3) {};
    \node[dot,two] (c3) at (2.6,-0.8) {};
    \node at (2.6,-0.17) {$\vdots$};
    \draw (a)--(p) (q)--(b) (p)--(c1)--(q) (p)--(c2)--(q) (p)--(c3)--(q);
    \node[font=\small] at (2.6,-1.25) {$k$ common $y$'s};
  \end{scope}
  \begin{scope}[xshift=7.6cm]
    \node[dot,one,label=above:$\rho$] (a) at (0,0) {};
    \node[dot,two,label=above left:$y_r$] (p) at (1.3,0) {};
    \node[dot,two,label=above right:$y_s$] (q) at (3.9,0) {};
    \node[dot,one,label=above:$\sigma$] (b) at (5.2,0) {};
    \node[dot,one] (c1) at (2.6,0.8) {};
    \node[dot,one] (c2) at (2.6,0.3) {};
    \node[dot,one] (c3) at (2.6,-0.8) {};
    \node at (2.6,-0.17) {$\vdots$};
    \draw (a)--(p) (q)--(b) (p)--(c1)--(q) (p)--(c2)--(q) (p)--(c3)--(q);
    \node[font=\small] at (2.6,-1.25) {$k$ common $x$'s};
  \end{scope}
\end{tikzpicture}
\caption{The core when two $x$'s are left, and when two $y$'s are left. Leaves are not drawn. One or both of the
outer vertices can be missing.}
\label{fig:two}
\end{figure}

Suppose that the core has exactly two $x$'s, $x_p$ and $x_q$ (Figure~\ref{fig:two}, left). The vertex $\alpha=y_q$, if it is
still there, is adjacent to $x_p$ only, and $\beta=y_p$, if it is still there, is adjacent to $x_q$ only. All other $y$'s are
adjacent to both. We call them \emph{common}. Their number $k$ is at least $1$ because the core is
connected. We put $u=\min(k,2)$. A bare vertex is free in the following cases and in no others: $x_p$ if $\alpha$ is gone,
$x_q$ if $\beta$ is gone, a common $y$ if $k\ge2$, and $\alpha$ and $\beta$ always.

\begin{lemma}\label{lem:twox}
A full position with exactly two $x$'s and $b\ge3$ $y$'s is worth $2$. If $b\ge4$ and $\alpha$ and $\beta$ are both there,
it is worth $3$.
\end{lemma}

This follows from the last two of the following three claims. If $\alpha$ or $\beta$ is gone, then $k\ge b-1\ge2$ and
Claim~\ref{cl:gone} gives $2$. If both are there, then $k=b-2$ and Claim~\ref{cl:both} gives $\min(b-2,2)+1$, which is $2$
for $b=3$ and $3$ for $b\ge4$.

\begin{claim}\label{cl:bait}
Suppose that $\beta$ is gone, $x_p$ and $\alpha$ are bare, $x_q$ and the common $y$'s are leafy, and Alice is to move. Then
the position is worth $u$.
\end{claim}

\begin{proof}
We use induction on $k$. Since $\alpha$ is there, $x_p$ is not free. Alice has three kinds of moves.

\emph{She takes $\alpha$.} Now $x_p$ is free, and Bob takes it. A full position is left whose core is a star with center $x_q$, and
Lemma~\ref{lem:star}(c) gives a second point.

\emph{She bares $x_q$.} It is free, and Bob takes it. A star is left with the bare center $x_p$, the bare $\alpha$ and
$k\ge1$ leafy $y$'s, and Lemma~\ref{lem:star}(b) gives a second point.

\emph{She bares a common $y$}, which is a point. If $k=1$, this is enough. If $k\ge2$, Bob takes this $y$, and by induction the
position is worth another point.
\end{proof}

\begin{claim}\label{cl:gone}
A full position in which $\alpha$ or $\beta$ is gone is worth $u$.
\end{claim}

\begin{proof}
We use induction on the number of core vertices. By symmetry let $\beta$ be gone.

\emph{Alice bares $x_q$, or she bares $x_p$ and $\alpha$ is gone too.} This $x$ is free, and Bob takes it. A full position
is left whose core is a star, and Lemma~\ref{lem:star}(c) gives a second point.

\emph{She bares $x_p$, and $\alpha$ is there.} Bob bares $\alpha$, and Claim~\ref{cl:bait} applies.

\emph{She bares $\alpha$}, which is a point. Bob takes $\alpha$, and by induction the position is worth $u$ more.

\emph{She bares a common $y$}, which is a point. If $k=1$, this is enough. If $k\ge2$, Bob takes this $y$, and by induction the position is
worth another point.
\end{proof}

\begin{claim}\label{cl:both}
Suppose that $\alpha$ and $\beta$ are both there and in the same state, leafy or bare, that $x_p$ and $x_q$ are in the same state, that
all common $y$'s are leafy, and that Alice is to move. Then the position is worth $u+1$ if $\alpha$ and $\beta$ are leafy, and
$u$ if they are bare.
\end{claim}

\begin{proof}
We use induction on the number of vertices that are left. As long as $\alpha$ and $\beta$ are there, neither $x_p$ nor
$x_q$ is free.

\emph{Alice bares $x_p$ or $x_q$.} Bob bares the other one, and we use induction.

\emph{She bares $\alpha$ or $\beta$}, which is a point. Bob bares the other one, and by induction the position is worth $u$ more.

\emph{She takes $\alpha$ or $\beta$}, which were bare. By symmetry let it be $\alpha$. If $x_p$ and $x_q$ are bare, then $x_p$ is
free now and Bob takes it. A star is left with the bare center $x_q$, the bare $\beta$ and $k\ge1$ leafy $y$'s, and
Lemma~\ref{lem:star}(b) gives a second point. If $x_p$ and $x_q$ are leafy, Bob takes $\beta$. Now the position is full, $\alpha$ and
$\beta$ are gone, and Claim~\ref{cl:gone} gives $u$ points.

\emph{She bares a common $y$}, say $z$, which is a point. If $k\ge2$, Bob takes $z$. By induction the position is worth
$\min(k-1,2)$ more, and one more than that if $\alpha$ and $\beta$ are leafy. With the point for $z$ this is enough. If
$k=1$ and $\alpha$ and $\beta$ are bare, the point for $z$ is enough. Let $k=1$, and let $\alpha$ and $\beta$ be leafy. Bob needs
one more point. If $x_p$ and $x_q$ are leafy, he bares $x_p$. No bare vertex is free then, so Alice bares $\alpha$ or $\beta$,
which is the point, or she bares $x_q$. So we may assume that $x_p$, $x_q$ and $z$ are bare and that Bob is to move. He bares
$\alpha$. Alice can bare $\beta$, which is the point, or take $\alpha$. In the second case $x_p$ is free, and Bob takes it. She has no other
move.
\end{proof}

\subsection{Two \texorpdfstring{$y$}{y}'s left}

Suppose that the core has exactly two $y$'s, $y_r$ and $y_s$ (Figure~\ref{fig:two}, right). Now $\rho=x_s$, if it is still
there, is adjacent to $y_r$ only, and $\sigma=x_r$, if it is still there, is adjacent to $y_s$ only. The other $x$'s are
\emph{common}, and their number is $k\ge1$. A bare vertex is free in the following cases and in no others: $y_r$ if $\rho$ is
gone, $y_s$ if $\sigma$ is gone, a common $x$ if $k\ge2$, and $\rho$ and $\sigma$ always. If $y_1$ is one of the two $y$'s, we
name them so that $y_r=y_1$.

\begin{lemma}\label{lem:twoy}
A full position with exactly two $y$'s and $a\ge3$ $x$'s is worth \textup{(i)} $1$, \textup{(ii)} $2$ if $a\ge4$,
\textup{(iii)} $2$ if $y_1$ is there, and \textup{(iv)} $3$ if $a\ge4$ and $y_1$ is there. Statement \textup{(i)} holds for
$a=1$ and $a=2$ as well.
\end{lemma}

\begin{claim}\label{cl:single}
Suppose that $k=1$, the common $x$, call it $z$, is bare, all other core vertices are leafy, and Bob is to move. Then the position
is worth $1$. If $\rho$ is there and $y_r=y_1$, it is worth $2$.
\end{claim}

\begin{proof}
\emph{First let $\sigma$ be gone.} Bob bares $y_s$. Now $y_s$ is free and $z$ is not. Alice has three moves.

If she takes $y_s$, then $z$ is free and Bob takes it. If $\rho$ is there, the position is full with the two core vertices
$y_r$ and $\rho$, and Lemma~\ref{lem:star}(c) gives a second point.

If she bares $\rho$, Bob takes $\rho$. Still $z$ is not free. So Alice bares $y_r$, which is a second point, or
she takes $y_s$, and then Bob takes $z$ for a second point.

If she bares $y_r$, Bob has a point. If $\rho$ is there, Bob bares it. If Alice then takes $\rho$, Bob takes $y_r$, which is free now,
and this is a second point if $y_r=y_1$. If she does not, she has to take $y_s$, and Bob takes $\rho$ for a second point.

\emph{Now let $\sigma$ be there.} Bob bares $\sigma$, and $\sigma$ is free while $z$ is not. If Alice bares $y_r$ or $y_s$, Bob has a point and takes
$\sigma$ for a second one. If she takes $\sigma$, we are in the first case. If she bares $\rho$, Bob takes $\rho$. After that she bares a $y$, which
is a second point, or she takes $\sigma$, and the first case, with $\rho$ gone, gives a second point.
\end{proof}

We also need a trick for Bob, the \emph{decoy}. Suppose that in a full position Alice bares one of the two
$y$'s, say $y$, which is a point. Let $\xi$ be the vertex that is adjacent to $y$ only, $\rho$ for $y_r$ and $\sigma$ for $y_s$. If $\xi$ is gone, then
$y$ is free and Bob takes it. If $\xi$ is there, Bob bares $\xi$. Now $\xi$ is free, and $y$ is not. If Alice takes
$\xi$, then $y$ is free and Bob takes it. In both cases we say that Bob \emph{wins} $y$. What is left is a full position
whose core is a star with the other $y$ in the center. If Alice does anything else, she bares another vertex, and Bob can
take $\xi$ with his next move for a point.

\begin{proof}[Proof of Lemma~\ref{lem:twoy}]
(i) If Alice bares a $y$ or an $x$ that is free, Bob gets a point at once. The only $x$ that may not be free is the
common one when $k=1$. Then Claim~\ref{cl:single} applies. This does not use $a\ge3$.

(ii) Since $a\ge4$ we have $k\ge2$, and every bare $x$ is free. If Alice bares an $x$, Bob takes it, at least
three $x$'s are left, and (i) gives a second point. If she bares a $y$, Bob has a point and uses the decoy. Either he
wins this $y$, and Lemma~\ref{lem:star}(c) gives a second point, or he takes $\xi$ for a second point.

(iii) If Alice bares an $x$ that is free, Bob takes it, and (i) gives a second point. If she bares an $x$ that is not free, then $k=1$, so $\rho$
and $\sigma$ are there because $a\ge3$, and Claim~\ref{cl:single} gives two points. If she bares $y_1$, Bob has a
point, and the decoy gives him $y_1$ or $\rho$ for a second one. If she bares $y_s$, Bob has a point. Either he wins $y_s$, and
Lemma~\ref{lem:star}(c) gives a second point, or he takes $\sigma$ for a second point.

(iv) Again $k\ge2$, and every bare $x$ is free.

If Alice bares an $x$, Bob takes it, at least three $x$'s are left, and (iii) gives two more points.

If she bares $y_1$, Bob has a point and uses the decoy. If he wins $y_1$, this is a second point, and Lemma~\ref{lem:star}(c)
gives a third. Otherwise $\rho$ is bare, and Alice has bared another vertex. If it is $y_s$, this is a second point, and Bob takes
$\rho$ for a third. If it is an $x$, Bob takes it for a second point, and it is Alice's move again. If she takes $\rho$, Bob takes $y_1$, and if
she does anything else, he takes $\rho$. This is a third point.

If she bares $y_s$, Bob has a point and uses the decoy. If he wins $y_s$, a full position is left whose core is a star with
center $y_1$ and at least three $x$'s, and Lemma~\ref{lem:star}(d) gives two more points. Otherwise $\sigma$ is bare, and Alice has bared
another vertex. If it is $y_1$, this is a second point, and Bob takes $\sigma$ for a third. If it is an $x$, Bob takes it for a second
point. If Alice now takes $\sigma$, Bob takes $y_s$, and Lemma~\ref{lem:star}(c) gives a third point. If she does anything
else, he takes $\sigma$ for a third point.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:family}}

The game starts in a full position. In the first phase, as long as both sides of the core have at least
three vertices, Bob takes the vertex $v$ that Alice has just bared. This is legal. Afterwards one side has at least two
vertices and the other at least three, and every core vertex is adjacent to all vertices of the other side but at most one. So every
vertex has a neighbor, and any two vertices on the side with at least two have a common neighbor. The core stays
connected, and the position is full again. Each round gives Bob a point, because $v$ is an $x$ that he takes or a $y$
that Alice has bared. The round in which $v=y_1$ gives him two points.

The first phase ends when one side has exactly two vertices. The other side then has at least three, because
each round takes only one vertex from the core. Let $a$ be the number of $x$'s and $b$ the number of $y$'s at that
moment. There were $2m-a-b$ rounds, so Bob has at least $2m-a-b$ points, and at least one more if $y_1$ is gone. In the
second phase he follows Lemma~\ref{lem:twox} or Lemma~\ref{lem:twoy}. Table~\ref{tab:count} lists all cases. The
condition $m\ge4$ is used in the rows with $b=m$ or $a=m$. In every case Bob gets at least $m+1$ points. \qed

\begin{table}[ht]
\caption{The points that Bob gets in the two phases.}
\label{tab:count}
\centering
\begin{tabular}{lllll}
\toprule
$x$'s left & $y$'s left & $y_1$ & first phase & second phase\\
\midrule
$a=2$ & $b=m$ & there & $m-2$ & $3$, Lemma~\ref{lem:twox}\\
$a=2$ & $3\le b\le m-1$ & there or gone & at least $m-1$ & $2$, Lemma~\ref{lem:twox}\\
$a=m$ & $b=2$ & there & $m-2$ & $3$, Lemma~\ref{lem:twoy}(iv)\\
$a=m$ & $b=2$ & gone & at least $m-1$ & $2$, Lemma~\ref{lem:twoy}(ii)\\
$3\le a\le m-1$ & $b=2$ & there & at least $m-1$ & $2$, Lemma~\ref{lem:twoy}(iii)\\
$3\le a\le m-1$ & $b=2$ & gone & at least $m$ & $1$, Lemma~\ref{lem:twoy}(i)\\
\bottomrule
\end{tabular}
\end{table}

\section{Weights 0 and 1}\label{sec:zeroone}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.93]
  \begin{scope}
    \node[big,one,label=below:$q$] (q) at (0,0) {1};
    \node[big,two,label=below:$p$] (p) at (1.1,0) {0};
    \node[big,one,label=below:$c$] (c) at (2.2,0) {0};
    \node[big,two,label=above left:$a$] (a) at (3.2,1.5) {1};
    \node[big,two,label=below left:$a'$] (A) at (3.2,-1.5) {1};
    \node[big,one,label=above right:$d$] (d) at (4.2,0.75) {1};
    \node[big,one,label=below right:$d'$] (D) at (4.2,-0.75) {1};
    \node[big,one,label=above right:$b$] (b) at (5.4,1.5) {1};
    \node[big,one,label=below right:$b'$] (B) at (5.4,-1.5) {1};
    \node[big,two,label=left:$f$] (f) at (5.4,0) {1};
    \node[big,two,label=above right:$e$] (e) at (7,0) {1};
    \node[small,two] (lq) at (0,0.95) {0};
    \node[small,one] (la) at (3.2,2.45) {0};
    \node[small,one] (lA) at (3.2,-2.45) {0};
    \node[small,two] (ld) at (3.35,0.33) {0};
    \node[small,two] (lD) at (3.35,-0.33) {0};
    \node[small,two] (lb) at (5.4,2.45) {0};
    \node[small,two] (lB) at (5.4,-2.45) {0};
    \node[small,one] (lf) at (6.15,0) {0};
    \node[small,one] (le) at (7.9,0) {0};
    \draw (q)--(p)--(c) (c)--(a) (c)--(A) (a)--(b) (a)--(d) (A)--(B) (A)--(D) (b)--(e)--(B) (b)--(f)--(B) (d)--(f)--(D)
          (q)--(lq) (a)--(la) (A)--(lA) (d)--(ld) (D)--(lD) (b)--(lb) (B)--(lB) (f)--(lf) (e)--(le);
  \end{scope}
  \begin{scope}[xshift=11.1cm]
    \node[big,one] (h5) at (90:1.55) {6};
    \node[big,two] (h1) at (30:1.55) {3};
    \node[big,one] (h3) at (-30:1.55) {1};
    \node[big,two] (h0) at (-90:1.55) {1};
    \node[big,one] (h4) at (-150:1.55) {0};
    \node[big,two] (h2) at (150:1.55) {3};
    \node[big,two] (h6) at (0,0) {1};
    \node[small,two] (l5) at (90:2.45) {3};
    \node[small,one] (l1) at (30:2.45) {1};
    \node[small,two] (l3) at (-30:2.45) {0};
    \node[small,one] (l0) at (-90:2.45) {0};
    \node[small,two] (l4) at (-150:2.45) {0};
    \node[small,one] (l2) at (150:2.45) {2};
    \node[small,one] (l6) at (30:0.78) {0};
    \draw (h5)--(h1)--(h3)--(h0)--(h4)--(h2)--(h5) (h6)--(h5) (h6)--(h3) (h6)--(h4)
          (h5)--(l5) (h1)--(l1) (h3)--(l3) (h0)--(l0) (h4)--(l4) (h2)--(l2) (h6)--(l6);
  \end{scope}
\end{tikzpicture}
\caption{Left: a counterexample with $20$ vertices and weights $0$ and $1$. Alice gets $4$ of $9$. Right: a
counterexample with $14$ vertices. It is the cube minus one vertex, with a leaf on each of the seven vertices that are
left. Alice gets $10$ of $21$.}
\label{fig:others}
\end{figure}

\begin{theorem}[\cite{iimizu}]\label{thm:twenty}
On the graph with $20$ vertices on the left of Figure~\ref{fig:others}, whose weights are $0$ and $1$ with total $9$, Alice
can secure $4$ and not more.
\end{theorem}

\begin{proof}
The proof in \cite{iimizu} consists of strategies that Lean has checked. Our proof is a direct computation.
There are $22{,}082$ nonempty sets of vertices that can be left at some moment of the game. For each of them the largest
total that the player to move can still secure follows from the values of the smaller sets. The programs \file{verify.py} and
\file{second\_check.py} (Section~\ref{sec:computations}) compute these values from the rules of the game. They were
written separately, and both find $4$ for Alice and $5$ for Bob.
\end{proof}

\begin{theorem}[by computation]\label{thm:least}
No counterexample to Conjecture~\ref{conj:half} with weights $0$ and $1$ has fewer than $20$ vertices. The weighted graph of
Theorem~\ref{thm:twenty} is the only one with $20$ vertices, up to isomorphism.
\end{theorem}

The first step is a description of the smallest counterexamples with these weights. The argument is essentially Hollom's, who used it for
graphs that are not bipartite in the proof of \cite[Theorem 3.1]{Hollom}. Its beginning is also in the proof of
\cite[Theorem 2.4]{EC}. A \emph{non-cut vertex} of a connected graph is a vertex whose removal leaves the graph connected.

\begin{lemma}\label{lem:reduction}
Let $G$ be a counterexample to Conjecture~\ref{conj:half} with weights $0$ and $1$ such that no counterexample with these
weights has fewer vertices. Then there is a connected bipartite graph $H$ such that $G$ arises from $H$ by attaching one leaf to every non-cut
vertex of $H$. The leaves have weight $0$, the non-cut vertices of $H$ have weight $1$, and its cut vertices have weight $0$
or $1$. The number of cut vertices of $H$ is even, and the total weight is odd.
\end{lemma}

\begin{proof}
Let $\delta$ be the largest number such that Alice can end the game on $G$ at least $\delta$ ahead of Bob. By assumption
$\delta<0$. If Alice removes a vertex $v$ and Bob answers with $u$, then $G-v-u$ is empty or a connected bipartite graph with an even number of
vertices, and by the choice of $G$ Alice can secure half of its weight. So she can play on without falling
further behind.

\emph{Every non-cut vertex of $G$ has weight $0$.} Otherwise Alice begins with a non-cut vertex of weight $1$. Bob's answer is worth
at most $1$, and after that she does not fall further behind, so $\delta\ge0$.

\emph{We have $\delta=-1$, and the total weight is odd.} Alice begins with any non-cut vertex. Bob's answer is worth at most $1$, so
$\delta\ge-1$. The total weight has the parity of $\delta$.

\emph{Every non-cut vertex $v$ of $G$ is a leaf, its neighbor $u$ has weight $1$ and no other leaf, and $G-v-u$ is connected.} If Alice
begins with $v$, she collects $0$, and since $\delta<0$ Bob has an answer $u$ with $w(u)=1$. By the first step $u$ is a cut vertex of
$G$. So $G-u$ is not connected, but $G-u-v$ is, and therefore $u$ is the only neighbor of $v$. If $u$ had another leaf, then $G-u-v$
would consist of this leaf alone, and $G$ would have three vertices, which is not an even number.

Now let $H$ be the graph that is left when all leaves of $G$ are removed. It is connected and bipartite, and by the third step all
its vertices are cut vertices of $G$. Let $u$ be a vertex of $H$. If $u$ has a leaf $v$ in $G$, then $w(u)=1$, and $H-u$ is
connected, because it arises from the connected graph $G-u-v$ by removing leaves. If $u$ has no leaf in $G$, then $G-u$ is not
connected. Each leaf of $G$ is in the same component of $G-u$ as its neighbor, so each component contains a vertex of $H$, and
$H-u$ is not connected either. Hence the vertices of $H$ that have a leaf in $G$ are exactly the non-cut vertices of $H$. If
$j$ is their number, $G$ has $|H|+j$ vertices, and this is even. So $|H|-j$, the number of cut vertices of $H$, is even.
\end{proof}

We keep the letter $j$ for the number of non-cut vertices of $H$, so $G$ has $|H|+j$ vertices. On a graph with two vertices
Alice takes the heavier one. Therefore $G$ has more than two vertices, $H$ has at least two, and $j\ge2$, because the leaves
of a spanning tree of $H$ are non-cut vertices of $H$. The next lemma lets us list the graphs $H$ with small $j$ without
listing all others.

\begin{lemma}\label{lem:growth}
If $v$ is a non-cut vertex of a connected graph $H$, then $H-v$ has at most as many non-cut vertices as $H$.
\end{lemma}

\begin{proof}
Let $u$ be a non-cut vertex of $H-v$ and a cut vertex of $H$. Then $H-u$ is not connected, but $H-u-v$ is, so $u$ is
the only neighbor of $v$. There is at most one such $u$, and $v$ itself is lost.
\end{proof}

So every connected bipartite graph with $n\ge2$ vertices, at most $K$ of them non-cut, arises from one with $n-1$ vertices,
at most $K$ of them non-cut, by joining a new vertex to some vertices of one class.

\begin{proof}[Proof of Theorem~\ref{thm:least}]
Let $G$ be a counterexample with weights $0$ and $1$ such that no counterexample with these weights has fewer vertices, and
suppose that $G$ has at most $20$ vertices. By Lemma~\ref{lem:reduction} it is given by a connected bipartite graph $H$ with
$|H|+j\le20$ and by the weights of the cut vertices of $H$. Since $j\ge2$, $H$ has at most $18$ vertices.

The programs \file{search1.cpp} and \file{search2.cpp} (Section~\ref{sec:computations}) list, up to isomorphism, all connected
bipartite graphs with $2$ to $11$ vertices and all those with $n=12,\dots,18$ vertices and at most $20-n$ non-cut vertices.
From this list they take the graphs $H$ for which $|H|+j$ is even and at most $20$, and they solve the game on $G$ for the
possible weights of the cut vertices. The first program does this for the weights with an odd total, which is enough by
Lemma~\ref{lem:reduction}, and the second for all weights. Table~\ref{tab:search} gives the numbers. Both programs find
exactly one case in which Alice cannot secure half, and it is the weighted graph of Theorem~\ref{thm:twenty}.
\end{proof}

\begin{table}[ht]
\caption{The exhaustive search. Both programs find the same numbers of graphs. The first solves the games with an odd
total, the second solves all.}
\label{tab:search}
\centering\small
\begin{tabular}{clrrrrc}
\toprule
& & & with $|H|+j$ even & games with & games with & Alice gets\\
$|H|$ & \multicolumn{1}{c}{$j$} & graphs $H$ & and at most $20$ & an odd total & any total & less than half\\
\midrule
2 to 11 & any & 30{,}613 & 10{,}075 & 38{,}061 & 76{,}972 & 1\\
12 & at most 8 & 14{,}879 & 10{,}838 & 128{,}800 & 257{,}600 & 0\\
13 & at most 7 & 11{,}459 & 8{,}847 & 347{,}136 & 694{,}272 & 0\\
14 & at most 6 & 5{,}735 & 4{,}752 & 670{,}464 & 1{,}340{,}928 & 0\\
15 & at most 5 & 1{,}714 & 1{,}507 & 796{,}160 & 1{,}592{,}320 & 0\\
16 & at most 4 & 293 & 274 & 567{,}296 & 1{,}134{,}592 & 0\\
17 & at most 3 & 22 & 21 & 172{,}032 & 344{,}064 & 0\\
18 & at most 2 & 1 & 1 & 32{,}768 & 65{,}536 & 0\\
\bottomrule
\end{tabular}
\end{table}

Theorem~\ref{thm:least} rests on Lemmas~\ref{lem:reduction} and~\ref{lem:growth} and on this computation. The two programs
have no code in common, but the second was written with knowledge of the first and follows the same plan. As a check, the
numbers of connected bipartite graphs with $2$ to $11$ vertices that they find are those of sequence A005142 in \cite{OEIS}.

\section{Related conjectures and theorems}\label{sec:consequences}

A \emph{fully spiked cycle} is a cycle with a leaf on every vertex, in \cite{DEM,Hollom} called the corona product of a cycle
and a point. Eoh and Choi \cite{EC} consider two properties of a graph $G$.
\begin{enumerate}
\item[(A)] On every connected induced subgraph of $G$ with an even number of vertices and for all weights $0$ and $1$ the first player can
secure half of the total weight.
\item[(B)] No induced subgraph of $G$ is a fully spiked cycle of odd length.
\end{enumerate}
They prove that (A) implies (B) \cite[Proposition 2.7]{EC} and conjecture that the two are equivalent \cite[Conjecture 3.1]{EC}. (We
use the numbers of the arXiv version.) Their Conjecture 3.2 says the same for arbitrary weights. Hollom
\cite{Hollom} refuted Conjecture 3.2 and proposed a weaker statement: if a graph with an even number of vertices has no
induced subgraph in a certain family $\mathcal D$, then the first player can secure half
\cite[Conjecture 4.1]{Hollom}. Every graph in $\mathcal D$ has an odd cycle.

\begin{corollary}\label{cor:related}
Conjecture 3.1 of Eoh and Choi and Conjecture 4.1 of Hollom are false.
\end{corollary}

\begin{proof}
A bipartite graph has no odd cycle. So it has property (B), and none of its induced subgraphs is in $\mathcal D$. The
graph of Theorem~\ref{thm:twenty} is bipartite and does not have property (A). It contradicts Conjecture 4.1 of Hollom as well, and
so does every graph of Theorem~\ref{thm:family}.
\end{proof}

For weights $0$ and $1$ Hollom proved that Conjecture~\ref{conj:half} and Conjecture 3.1 of Eoh and Choi are equivalent
\cite[Theorem 3.1]{Hollom}, and noted that Conjecture~\ref{conj:half} was open even for these weights.
Theorem~\ref{thm:twenty} settles both. Moreover, the argument in Hollom's proof shows that a smallest counterexample to
Conjecture 3.1 is bipartite: otherwise it would contain a fully spiked cycle of odd length as an induced subgraph. So by
Theorem~\ref{thm:least} the graph of Theorem~\ref{thm:twenty} is also the smallest counterexample to Conjecture 3.1, and the
only one with $20$ vertices.

There is no conflict with two theorems about such weights. Eoh and Choi prove (A) for graphs without an
induced fully spiked cycle of any length \cite[Theorem 2.4]{EC}. The graph of Theorem~\ref{thm:twenty} contains one of
length four, formed by $b$, $e$, $b'$, $f$ and their leaves. Correia \cite{Correia} proves Conjecture~\ref{conj:half} for
graphs without an induced star with three edges, each divided by a new vertex, if adjacent vertices of positive weight have
the same weight. Weights $0$ and $1$ satisfy this condition. In the graph of Theorem~\ref{thm:twenty} the vertices $f$, $b$, $b'$, $d$ and the leaves
of the last three form such a star.

\section{Questions}\label{sec:questions}

The cube with its leaves is not the smallest counterexample.

\begin{proposition}[by computation]\label{prop:fourteen}
On the graph with $14$ vertices on the right of Figure~\ref{fig:others}, whose total weight is $21$, Alice can secure $10$ and
not more.
\end{proposition}

The proof is the same as for Theorem~\ref{thm:twenty}, with the same two programs and $1{,}633$ sets of vertices. We do not know
whether $14$ is the smallest possible number of vertices.

\begin{question}\label{q:smaller}
Is there a counterexample to Conjecture~\ref{conj:half} with fewer than $14$ vertices?
\end{question}

\begin{question}[Walczak {\cite[Problem 10.2]{Walczak}}]\label{q:share}
Is there a constant $c>0$ such that on every connected bipartite graph with an even number of vertices and nonnegative weights
the first player can secure at least $c$ times the total weight?\footnote{In \cite[Section 1]{GMW} this version is mentioned as a
conjecture of Seacrest and Seacrest.}
\end{question}

This question stays open. By Theorem~\ref{thm:twenty} such a constant is at most $4/9$, and none of our examples gives the first player a smaller share.
For general graphs there is no such constant, as the complete graphs with leaves in the introduction show
\cite[Example 2]{MW}, and large girth does not help \cite[Theorem 2]{CKMSV}. Both constructions attach a leaf of weight $0$ to
every vertex of a graph in which any two large disjoint sets of vertices are joined by an edge. A bipartite graph is not like
that, because one of its classes contains at least half of the vertices and no edges.

\section{Computations}\label{sec:computations}

All programs are in the repository \cite{Ireland}. Those in Python need no other packages and run for a few seconds, if
nothing else is said. The repository also has the proof of Theorem~\ref{thm:family} in the file \file{proof.md}, in another
arrangement and with other numbers for the lemmas.

\begin{itemize}
\item \file{verify.py} knows only the rules of the game. It reads the graphs of Figures~\ref{fig:cube} and~\ref{fig:others} from
the file \file{boards.json}, checks that they are connected and bipartite with an even number of vertices, and computes what both
players get with best play. With the option \file{-{}-family 6} it does the same for the graphs $G_m$ with $m=3$ to $6$, which takes
up to half a minute.
\item \file{second\_check.py} checks the graphs of Figures~\ref{fig:cube} and~\ref{fig:others} with separately written code and
exact fractions.
\item \file{strategy.py} plays Bob's strategy of Section~\ref{sec:family}, written out case by case, against every possible play of
Alice for $m=4$ to $7$. It would stop if the proof had no answer to a legal move of Alice, if an answer were not legal,
or if Bob got fewer points than a lemma promises.
\item \file{search/search1.cpp} and \file{search/search2.cpp} (C++) make the search in the proof of
Theorem~\ref{thm:least}. On one core of a desktop computer (AMD Ryzen 7 5800X) they take about half a minute and about three
minutes. The script \file{search/run.sh} builds and runs both, and compares the results with the expected ones and the
counterexample with the graph of Theorem~\ref{thm:twenty}.
\end{itemize}

No computation is used in the proofs of Theorem~\ref{thm:family}, of the lemmas and of the claims.
Corollary~\ref{cor:related} rests on Theorem~\ref{thm:twenty} for the conjecture of Eoh and Choi, and only on
Theorem~\ref{thm:family} for that of Hollom.

\subsection*{Acknowledgments}
The examples, the proofs, the programs and the text were made with generative AI tools under the author's
direction. The author takes full responsibility for the contents.

\end{document}